\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=23mm,top=21mm,bottom=23mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Couplings of linear extensions and sharp cross-product inequalities for finite posets},pdfauthor={Luke},pdfsubject={Combinatorics of finite posets}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sm}{\setminus}
\newcommand{\Pa}{\mathsf P}
\newcommand{\Qa}{\mathsf Q}
\newcommand{\W}{F_w}
\title{\vspace{-2em}\Large\bfseries Couplings of linear extensions\\and sharp cross-product inequalities for finite posets}
\author{Luke}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
How does the set preceding the middle of three marks in a random
linear extension change when their successive rank gaps go from
$(i,j+1)$ to $(i+1,j)$? We couple the two uniform laws so that this
set loses no element and gains at most one. The coupling holds at
arbitrary width and allows a log-concave weight on the position of the
first mark. We use it to prove that the optimal multipliers on the
right of the Chan--Pak--Panova inequalities CPC1 and CPC2 at positive
indices $k,\ell$ are $(k+1)/k$ and $(\ell+1)/\ell$, respectively.
Both are attained in width two. A poset with five linear extensions
contradicts their Corollary~7.3 and, after permuting the marks, the
signed width-two inequality. It satisfies the original positive-gap
conjecture of Brightwell, Felsner and Trotter.
\end{abstract}

\section{A coupling for two rank gaps}
Write a linear extension of a finite poset $P$ as a word, with $f(v)$
the position of $v$ starting at one. Fix three distinct marks $x,y,z$.
We call $f(y)-f(x)$ and $f(z)-f(y)$ the two gaps and write $F(i,j)$
for the number of words with gaps $(i,j)$.

Transferring one unit from the second gap to the first keeps the distance
from $x$ to $z$ fixed. Their absolute positions are free to change.
To track the letters that can move past $y$, put
\[
 C=\{v\in P:v\parallel y\},\qquad T(f)=\{v\in C:f(v)<f(y)\}.
\]
The full set before $y$ is the disjoint union of $T(f)$ and the strict
predecessors of $y$. A coupling is a joint law with specified marginals.

\begin{theorem}[Coupling at the middle mark]\label{thm:coupling}
Let $i,j\ge1$. Give each word weight $w(f(x)-1)$, where
$w:\mathbb Z\to[0,\infty)$ is log-concave with interval support.
Let $\Qa$ and $\Pa$ be the normalized laws on words with gaps
$(i,j+1)$ and $(i+1,j)$, respectively. If both total weights are
positive, there is a coupling of $f_{\Qa},f_{\Pa}$ for which, almost surely,
\[
 \boxed{\quad T(f_{\Qa})\subseteq T(f_{\Pa}),\qquad
             |T(f_{\Pa})\sm T(f_{\Qa})|\le1 .\quad}
\]
\end{theorem}

The uniform case takes $w=1$. Since the possible gains are disjoint,
the probability that $T$ changes is $\sum_{c\in C}(\Pa(c\in T)-\Qa(c\in T))$.
The same control holds along a whole diagonal.

\paragraph{Corollary (Coupling along a diagonal).}
Fix $1\le r\le s<d$ and a common weight as in Theorem~\ref{thm:coupling}.
For $r\le j\le s$ let $\mu_j$ be the law at gaps $(j,d-j)$, assuming
positive mass at every step. There is a joint law of $f_j\sim\mu_j$
such that almost surely, writing $T_j=T(f_j)$,
\[
 T_r\subseteq\cdots\subseteq T_s,\qquad
 |T_{j+1}\sm T_j|\le1\quad(r\le j<s),\qquad |T_s\sm T_r|\le s-r.
\]
The ranks of $x,z$ are nonincreasing and that of $y$ is nondecreasing.

\begin{proof}
For each $j<s$ take the adjacent coupling $\pi_j$ from
Theorem~\ref{thm:coupling} with indices $(j,d-j-1)$. Start with
$f_r\sim\mu_r$ and, given $f_j=f$, draw $f_{j+1}=g$ with probability
$\pi_j(f,g)/\mu_j(f)$ on the support of $\mu_j$. Inductively each
adjacent pair has law $\pi_j$, so all inclusions hold together and
the gains add. Each gain moves $y$ one place right because
$f_j(y)=1+|P_{<y}|+|T_j|$. The outer ranks are $f_j(y)-j$ and
$f_j(y)-j+d$, so they stay fixed on a gain and move one place left
otherwise.
\end{proof}

The key step in Theorem~\ref{thm:coupling} is to pass from individual
membership probabilities to one joint law. We compare the mass of each family of cuts $T$ under $\Pa$
with that of its allowed neighbors under $\Qa$. A violating family
would have positive covariance under $\Pa$ with every varying membership
indicator and nonnegative covariance with each threshold of the suffix
length $b=|P|-f(z)$. When $T$ varies, this contradicts the fact that
$|T|+b$ is constant at a fixed second gap.

\section{Five words and two sharp bounds}
Take the order generated by $x<y<z$, $u<y$ and $x<d<z$.
The chains $x<d<z$ and $u<y$ partition it, and $u\parallel x$.
Without $d$ the only words are $uxyz$ and $xuyz$. Restoring $d$
anywhere between $x$ and $z$ gives the complete list below.
\[
\begin{array}{ccc}\toprule
 \text{word}&\text{gaps at }(x,y,z)&\text{gaps at }(x,z,y)\\ \midrule
 uxdyz&(2,1)&(3,-1)\\
 uxydz&(1,2)&(3,-2)\\
 xudyz&(3,1)&(4,-1)\\
 xduyz&(3,1)&(4,-1)\\
 xuydz&(2,2)&(4,-2)\\ \bottomrule
\end{array}
\]
In particular,
\[
          F(3,1)F(1,2)=2>1=F(2,1)F(2,2).
\]
This violates CPC1 in Chan, Pak and Panova \cite[p.~556, Corollary~7.3]{CPP}.
Reversing the order and the marks violates CPC2. Five words are
necessary for either violation. Indeed, Theorem~\ref{thm:main} below
forces all four counts to be positive in a violation. The cells are
disjoint and at least one count exceeds one.

The same example locates the problem in the signed formulation cited
in the proof of that corollary. With marks $x,z,y$ the table is
$F'(a,b)=F(a+b,-b)$. On rows $3,4$ and columns $-2,-1$ it reads
\[
             \begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
The signed inequality in \cite[(3.1), Theorem~3.3]{Width} requires
this determinant to be nonpositive. Here it equals $1$, and both
column indices are negative.

The conjecture of Brightwell, Felsner and Trotter
\cite[Conjecture~3.1]{BFT} asks for
\begin{equation}\label{eq:ordinary}
 F(k,\ell)F(k+1,\ell+1)\le F(k+1,\ell)F(k,\ell+1)
                    \qquad(k,\ell\ge1).
\end{equation}
Here the left side vanishes for every such pair, since the sum of the
two gaps takes only the values $3,4$. The width-two results for positive
gaps \cite[Theorems~1.4 and~1.6]{Width} are unaffected.

\subsection*{The sharp inequalities}
\begin{theorem}\label{thm:main}
For every finite poset, every ordered triple of distinct marks and every
$k,\ell\ge1$,
\begin{align}
 F(k+2,\ell)F(k,\ell+1)
 &\le \frac{k+1}{k}\,F(k+1,\ell)F(k+1,\ell+1),\label{eq:first}\\
 F(k,\ell+2)F(k+1,\ell)
 &\le \frac{\ell+1}{\ell}\,F(k,\ell+1)F(k+1,\ell+1).\label{eq:second}
\end{align}
Both constants are optimal at each pair of indices, even in width two.
More generally, for any log-concave $w:\mathbb Z\to[0,\infty)$ with
interval support, \eqref{eq:first} holds with each word weighted by
$w(f(x)-1)$, and \eqref{eq:second} with weight $w(|P|-f(z))$, where
$P$ is the poset.
\end{theorem}

With unit weights and multipliers replaced by $1$, these are CPC1
and CPC2 of \cite[Theorem~1.7]{CPP}. Chan, Pak and Panova proved
both unweighted bounds with multiplier $2$ \cite[Lemma~3.5]{CPP}.
Their width-three construction in
\cite[Proposition~7.1]{CPP} already gives the ratio $\ell/(\ell+1)$
of the unmultiplied right side to the left side of \eqref{eq:second}
where their construction applies. Their Proposition~7.2 relates
CPC2 to signed gaps by interchanging the first two marks.

\paragraph{Relation to Ma's inequalities.}
We may take $n=|P|\ge k+\ell+3$, since otherwise both left products
vanish. For $G(a,b)=F(a+1,b+1)/(a!\,b!)$, the unweighted form of
\eqref{eq:first} reads
\[
        G(k+1,\ell-1)G(k-1,\ell)\le G(k,\ell-1)G(k,\ell).
\]
This is Ma's \texttt{vC2} at $(a,b)=(k+1,\ell-1)$, and
\eqref{eq:second} is \texttt{vC1} at $(k-1,\ell+1)$
\cite[Definition~1.1]{MaArrays}. Put $c=n-3-a-b$.
In both comparisons replacing $G$ by $v=G/c!$ on the simplex divides
each product by the same $c!(c+1)!$.
Ma states the comparisons for three families of unbounded width, for
width at most two and for $n\le6$ \cite[Theorems~5 and~6(2)]{MaArrays}.
The lifting theorem \cite[Theorem~6(1)]{MaArrays} assumes M-concavity
of $v$, which already includes both comparisons, and the ordinary
inequality \eqref{eq:ordinary}. Here we prove the two comparisons for
every poset, allow exterior weights and determine the best constants.

\paragraph{Two absolute ranks.}
Let $M(r,s)$ count extensions placing distinct $u,v$ at ranks $r,s$,
where $u\not>v$. Adjoin a new least element
$\bot$ and take the marks $\bot,u,v$. Then $F(i,j)=M(i,i+j)$. Taking $k=r-1$
and $\ell=b=s-r-1$ in \eqref{eq:second} gives
\[
 b\,M(r-1,s)M(r,s-1)
 \le (b+1)\,M(r-1,s-1)M(r,s)\qquad(r\ge2,\ b\ge1).
\]
This is the normalized \texttt{m6} inequality. Ma gives the factor $b+1$
for $b=1$ and $2(b+1)$ in general \cite[Theorem~6(2)]{MaRanks}.
Our bound includes the case $b\ge2$ with $u$ minimal and
$v$ maximal asked about in \cite[Open Problem~8(2)]{MaRanks}.

For the same triple, put $(r,s)=(k+1,k+\ell+1)$.
If $s+1$ is an available rank, Ma's $\mathrm{F1}^*$
\cite[Theorem~5(3)]{MaRanks} gives
\[
 \begin{aligned}
 &r M(r,s)M(r,s+1)-(r-1)M(r-1,s)M(r+1,s+1)\\
 &\hspace{8em}\ge M(r,s)M(r+1,s+1).
 \end{aligned}
\]
Dropping the nonnegative right side gives \eqref{eq:first} in this
case. If $s+1$ exceeds the original size the left product in
\eqref{eq:first} vanishes. For three arbitrary marks a gap count sums
over all positions of the first mark. Multiplying two such sums
introduces terms from different positions.

\paragraph{Equality.}
Start with a chain from $x$ through $y$ to $z$ of successive distances
$k,\ell$. With $s$ the first point after $x$, add just $u<s$ and
$x<d<z$, taking transitive closure. The chain $x<d<z$ and the chain
of $u$ followed by the old interior points give width two, since
$u\parallel x$. On deleting $d$, the letter $u$ immediately precedes
or immediately follows $x$. The numbers of positions for $d$ in the
two gaps are $(k,\ell)$ and $(k+1,\ell)$, respectively. Thus
\[
\begin{array}{ccccc}\toprule
 (r,t)&(k+2,\ell)&(k,\ell+1)&(k+1,\ell)&(k+1,\ell+1)\\ \midrule
 F(r,t)&k+1&\ell&k&\ell\\ \bottomrule
\end{array}
\]
lists all nonzero counts. This gives equality in \eqref{eq:first}.
Duality interchanges the gaps and gives sharpness in \eqref{eq:second}.
In fact $k+\ell+3$ points are necessary for a positive left side in
either bound, by the largest sum of gaps there.

\paragraph{How the results fit together.}
At positive gaps we may impose $x<y<z$ and take the transitive closure.
If this creates a cycle all positive-gap counts vanish. Otherwise it
preserves the words in question. Any newly forced membership before
$y$ is common to both laws, so a coupling in the enlarged order gives
the same conclusion for the original $T$.

Section~\ref{sec:exchange} proves two rank comparisons.
Section~\ref{sec:move} uses them to prove Theorem~\ref{thm:coupling}
under hypotheses making every ideal of $C$ available.
Section~\ref{sec:limit} compares insertions between $x$ and $y$ in the
coupled words. The two numbers of insertion positions are $i-1$ and
$i$, giving the multiplier in \eqref{eq:first} for $i=k+1$.
Section~\ref{sec:remove} removes the hypotheses for both theorems
by recovering the counts at each individual ideal.

\section{Two comparisons of ranks}\label{sec:exchange}
For a single mark, the prefix comparison in Lemma~\ref{lem:exchange}(1)
appears in Virtanen \cite[Theorem~1.2]{V} and Ma
\cite[Theorem~1(2)]{MaRanks}. Ma also compares individual membership
probabilities when two fixed ranks shift together
\cite[Theorem~1(3)]{MaRanks}. The block chain below uses Ma's product of endpoint probabilities to
couple several prefixes simultaneously. In Theorem~\ref{thm:coupling} the two gaps change and
the absolute ranks can vary. A comparison at one fixed rank alone does
not control how the two laws mix over ranks.

The prefix at a mark consists of the letters strictly before it. All orders
on subsets are induced. Write $H+c$ for the addition of a new maximal
element to $H$, with any prescribed predecessor ideal.

\begin{lemma}\label{lem:exchange}
In each case below, take the uniform law subject to the specified
ranks, assuming feasibility in both orders. The words can be coupled
so that every marked prefix gains one letter and loses none.
\begin{enumerate}
\item A chain of marks has prescribed positions, all increased by one
in the second law. Consecutive marks have at least one unmarked position
between them, and no unmarked point lies strictly between two marks
in the partial order.
\item One mark in $H$ and in $H+c$ has the same position counted from
the end, the last position being one.
\end{enumerate}
\end{lemma}

Part~2 also follows from the coupling used for
\cite[Theorem~7(1)]{MaRanks}. The forward rank of the mark
increases by one and that of each old letter increases by at most one,
so every old prefix letter stays before the mark. We give a common proof of both parts.

\begin{proof}
For a block $B$ of letters let $e(B)$ count its words, with
$e(\varnothing)=1$, and let $p_B,q_B$ be the last- and first-letter
probabilities. Extend $B$ of size $m$ by one minimal or one maximal
point to get $B_-$ or $B_+$, respectively. Every $v\in B$ satisfies
\begin{equation}\label{eq:endpoints}
 q_{B_-}(v)\le\frac m{m+1}q_B(v)\le q_{B_+}(v),
 \qquad
 p_{B_+}(v)\le\frac m{m+1}p_B(v)\le p_{B_-}(v).
\end{equation}
These bounds also follow from \cite[Theorem~1(1)]{MaRanks} by taking
one added point isolated and using duality. For a direct proof, consider
the uniform law on the order polytope
$\{s\in[0,1]^B:s_a\le s_b\text{ if }a<b\}$. Increasing functions
are positively associated by FKG \cite{FKG}. Apply the finite inequality
to order-preserving grid assignments, closed under minimum and maximum,
and pass to Riemann sums. Integrating out the added minimal point
$d$ weights the old law by $\min_{v>d}s_v$, an increasing function.
For a maximal addition $t$ the weight is $1-\max_{v<t}s_v$, decreasing.
Empty constraints give weight one. Thus the event $s_v\le\epsilon$
becomes weakly less likely in the first case and weakly more likely in
the second. Its old probability is $m\epsilon q_B(v)+O(\epsilon^2)$,
since the equal-volume word simplices assign the order statistics of
$m$ independent uniforms to a uniform word. This proves the first
comparison, and reversal proves the second.

\paragraph{The chain on blocks.}
Keep just the sets of letters in the blocks separated by the marks,
including the two exterior blocks. The mass of a state is proportional
to $\prod_B e(B)$. At each mark $w$, with adjacent blocks $B,F$, propose
at rate one a last letter $a$ of $B$ and independently a first letter
$b$ of $F$ according to $p_B,q_F$. Exchange them if $a,w,b$ are pairwise incomparable.
An empty block gives a null proposal. The test is exact since these
three can occur consecutively. For a legal jump the two block factors
times its rate are $e(B\sm\{a\})e(F\sm\{b\})$, unchanged on reversal.

These jumps connect the states. First work with words,
allowing free reordering within blocks. At the first mismatch with a
target word, say at position $h$, let the desired letter $b$ currently
be at $j>h$. Among positions $h,\ldots,j-1$ take the last whose letter
$a$ has target position at least $j$. Such a position exists by counting.
Neither letter is marked. All predecessors of $b$ precede $h$, and
no successor of $a$ lies between $a$ and $b$, by the choice of $a$.
Thus the letters are incomparable with each other and all intervening
letters. Swapping them moves $b$ towards $h$. Repetition reaches the
target.

A swap of this kind across at most one mark is already allowed.
For a swap across at least two, first move $a$ to the end of its
block and $b$ to the start of its block. These internal moves are
legal and can be undone after the swap since both letters commute
with those they pass. Some unmarked letter between the
first and last crossed marks is incomparable with the first or with
the last, by the hypotheses in part~1. In the first case choose the
earliest such letter $v$ incomparable with the first mark. It has no
predecessor between that mark and $v$, since any such predecessor
would also be incomparable with the mark. Thus $v$ can move left
to $a$'s position. In the three relevant positions perform
\[
                   a\,v\,b\ \longrightarrow\ v\,a\,b\
                   \longrightarrow\ v\,b\,a\
                   \longrightarrow\ b\,v\,a .
\]
Each swap crosses fewer marks, and its two letters are incomparable
with all intervening letters. The choice at the last mark is dual. This proves connectivity
by induction.

\paragraph{Starting the coupling.}
For part~1, starting with an earlier word, enlarge the first block
by one. To fill a vacancy just before a mark, take the first letter
after it incomparable with it. Such a letter exists because the
later ranks allow fewer letters after that mark, and this part of
the word is still untouched. The chosen letter can pass all intervening
letters, which are successors of the mark. Fill the resulting vacancy
at the end of its old block in the same way, stopping at the final
block. Each prefix gains one letter. This also shows that the feasible
translations form an interval, since any later feasible ranks suffice
for the argument. For part~2 the same construction starts with a word
of $H$ followed by $c$, viewed as a word of $H+c$ before shifting
the mark.

\paragraph{Coupled jumps.}
Use primes for the second state. At a mark $w$ write $v$ for the
extra letter of its prefix. Comparing nested prefixes at neighboring
marks shows that either $B'=B$ or $B'$ adds $v$ as a maximal point,
possibly also losing a minimal point. Likewise $F'=F$ or $F'$ loses
$v$ as a minimal point, possibly gaining a maximal point. Indeed,
a letter newly included in an ideal is maximal when it is the only
addition, and the old ideal contains all its predecessors. At the
outer boundaries the initial sets are both empty, and the final sets
are identical or differ by the new maximal element $c$ of part~2.

By \eqref{eq:endpoints} we can couple the last letters so that
$a'=a$ or $a'=v$, by matching the second law's mass on common letters.
Independently couple the first letters so that $b=b'$ or $b=v$.
An empty block supplies a null symbol, which precludes a jump.
Call the first chain lower and the second upper. Only the prefix at
$w$ can change. Use the following rules to preserve nesting.
\begin{itemize}
\item If both proposals match, the legality tests agree. Make both moves
or neither.
\item If only the last letters differ, legality below implies legality
above. In that case $v$ is incomparable with $w$ and the common $b$.
An old $v$ was after $w$ below and is before $w$ above.
If in $F$ it is minimal there along with $b$, and if farther right
it changes order with $b$. A new $v=c$ is maximal and precedes both
above. Perform both legal moves together, or the upper move alone,
which drops $v$.
\item If only the first letters differ, legality above implies legality
below. Here $b=v$ is old and changes order with $w$. It is maximal
in $B'$ along with the common $a$ or lies farther left above. Make
both legal moves together, or the lower move alone, which adds $v$.
\item If both pairs differ, $a'=b=v$. Write $S$ for the lower prefix
and $S\cup\{v\}$ for the upper one. A legal lower jump alone gives
$(S\sm\{a\})\cup\{v\}$, still a subset of the old upper prefix.
A legal upper jump alone gives $S\cup\{b'\}$, still containing $S$.
If both jumps are legal, performing them together would put $v$ in
the lower prefix and remove it from the upper one. We give the two
jumps separate transitions, each at the full joint proposal rate.
\end{itemize}

\paragraph{Checking the marginal rates.}
Fix the current pair of block states $(s,t)$ and one mark.
Write $\alpha=(a,b)$ and $\beta=(a',b')$ for the proposals.
If $\lambda$ couples the last letters and $\nu$ couples the first,
their joint proposal rate is
$\rho_{\alpha\beta}=\lambda(a,a')\nu(b,b')$. Independence gives
\[
 \sum_\beta \rho_{\alpha\beta}=p_B(a)q_F(b),\qquad
 \sum_\alpha \rho_{\alpha\beta}=p_{B'}(a')q_{F'}(b'),
\]
with unit mass on the null symbol for an empty block.
Write $s_\alpha,t_\beta$ for the updated states, with an illegal or
null proposal leaving its state unchanged.

For a test function $g$ on pairs, an ordinary joint proposal contributes
$\rho_{\alpha\beta}[g(s_\alpha,t_\beta)-g(s,t)]$ to the generator.
In the last case above its contribution is instead
\[
 \rho_{\alpha\beta}\big[g(s_\alpha,t)-g(s,t)\big]
 +\rho_{\alpha\beta}\big[g(s,t_\beta)-g(s,t)\big].
\]
When $g(s,t)=h(s)$, the second difference vanishes. Both rules therefore
give exactly $\rho_{\alpha\beta}[h(s_\alpha)-h(s)]$. Taking $g(s,t)=h(t)$
keeps just the upper increment. When both jumps are legal the pair can
leave at total rate $2\rho_{\alpha\beta}$ from this proposal, but each
coordinate jumps at rate $\rho_{\alpha\beta}$. Halving the rates would
give incorrect marginals.

Summing over proposals and marks, the joint generator $\mathcal G$
and the two original generators $\mathcal G_1,\mathcal G_2$ satisfy
\[
 \mathcal G(h\circ\pi_r)=(\mathcal G_r h)\circ\pi_r\qquad(r=1,2),
\]
where $\pi_r$ is coordinate projection. The finite chain on nested
pairs has a stationary law $\mu$. Integrating the identities against
$\mu$ gives $\int\mathcal G_r h\,d(\pi_r)_*\mu=0$ for every $h$.
Each marginal is therefore stationary for its own chain. Reversibility
and connectivity identify it with the prescribed block law.
Sampling the internal words uniformly completes the coupling.
\end{proof}

Fix $x\in H$ and let $u_r(H)$ count words of $H$ with $x$ in reverse
position $r$.
\begin{lemma}\label{lem:one}
Let $K=H$ or $K=H+d$, where $c,d$ are distinct maximal additions
to $H$ that remain maximal together. If $u_r(H)u_{r+1}(K)>0$, then
\begin{equation}\label{eq:one}
           \frac{u_{r+1}(K+c)}{u_{r+1}(K)}
                    \ \ge\ \frac{u_r(H+c)}{u_r(H)} .
\end{equation}
\end{lemma}
\begin{proof}
We may assume $u_r(H+c)>0$.
First take $K=H$. Appending $c$ gives $u_{r+1}(H+c)>0$. At reverse rank $s$ write
$L_s,R_s$ for the probabilities of having an incomparable letter
immediately to the left or right of $x$, respectively. At a common
rank, passing from $H$ to $H+c$ increases $L_s$ and decreases $R_s$
weakly. Indeed, in Lemma~\ref{lem:exchange}(2) the prefix gains a
maximal letter, reducing the last probabilities of all predecessors of
$x$ by \eqref{eq:endpoints}. An empty old prefix gives $L_s=0$.
The suffix stays fixed or replaces a minimal letter by $c$, increasing
the first probabilities of common successors of $x$. Every old successor
remains, and a new one can only increase the probability of failure.

Swapping adjacent letters gives $u_r L_r=u_{r+1}R_{r+1}>0$ in each
order. For positivity, list the predecessors of $x$, then its
incomparable letters in extension order, then its successors. Inserting
$x$ anywhere in the middle list realizes the entire possible rank
interval and permits a swap between consecutive ranks. Comparing
$L_r/R_{r+1}$ now proves \eqref{eq:one}. This is the unstarred
\texttt{H1} discussed in \cite[Theorem~5(2) and proof]{MaRanks}.

For $K=H+d$, compare $K$ with $K+c$ at reverse rank $r+1$.
Appending $d$ to a word counted by $u_r(H+c)$ gives the latter rank.
The probability of ending in $d$ cannot increase. Indeed the upper
suffix can contain $d$ only if the lower does, and \eqref{eq:endpoints}
decreases its last probability under the same replacement as above.
Deleting a final $d$ gives
\[
             \frac{u_r(H)}{u_{r+1}(K)}
                 \ge\frac{u_r(H+c)}{u_{r+1}(K+c)} .
\]
This is Ma's double-maximal inequality \cite[Theorem~7(1)]{MaRanks}
at forward rank $|H|+1-r$ with the two additions $c,d$.
\end{proof}

\section{Moving one unit across the middle mark}\label{sec:move}
Fix $i,j\ge1$. For the moment assume
\begin{equation}\label{eq:reg}
 \{v:v>x\}=\{v:v\ge y\},\qquad
 \{v:v<z\}=\{v:v\le y\},
\end{equation}
and assume at least $i$ letters below $y$ are incomparable with $x$,
and at least $j$ above $y$ are incomparable with $z$.
Section~\ref{sec:remove} removes these restrictions.

Write $C=\{v:v\parallel y\}$ and let $T$ be the set of its elements
preceding $y$. This is an ideal of $C$. For each such ideal $K$, put
\[
 H_K=P_{<y}\cup K,\qquad
 D_K=\big(P_{>y}\cup(C\sm K)\big)^{\rm op},
\]
where $P$ denotes the poset and the superscript reverses its order.
Use $u$ for the reverse rank of $x$ on $H_K$ and of $z$ on $D_K$.
By \eqref{eq:reg} each mark is maximal on its side. The two size
assumptions and the rank interval in Lemma~\ref{lem:one} give
\begin{equation}\label{eq:cut}
  \#\{f:T=K,\ \text{gaps }(r,t)\}=u_r(H_K)u_t(D_K)>0
                   \quad(1\le r\le i+1,\ 1\le t\le j+1).
\end{equation}
Indeed, the two words concatenate freely on either side of $y$ after
reversing the right word. We call $T$ the cut at $y$.

Let $a=f(x)-1$, the prefix length at $x$. Allow a weight $w(a)$
on each word, where $w$ is nonnegative, log-concave
($w(a)^2\ge w(a-1)w(a+1)$) and has interval support.
We need this freedom to condition on intervals during the proof.

\begin{proof}[Proof of Theorem~\ref{thm:coupling} under the extra hypotheses]
We seek a joint law of the two cuts with
\begin{equation}\label{eq:cover}
               T_{\Qa}\subseteq T_{\Pa},\qquad
               |T_{\Pa}\sm T_{\Qa}|\le1 .
\end{equation}
It suffices to couple cuts, since given each cut we can sample the
corresponding word conditionally.

\paragraph{Ordering the exterior ranks.}
We first compare the positions of $x$. Write $Q_a,P_a$ for the
\emph{unweighted} counts at prefix length $a$. We claim
\begin{equation}\label{eq:anchor}
                 Q_{a'}P_a\ge Q_a P_{a'}\qquad(a'>a).
\end{equation}
Delete $y$, keeping all comparisons between surviving letters.
Introduce separators $L,R$ on a marked chain $x\le L<R\le z$.
Prescribe $i-1$ old letters between $x,L$, a single letter $v$
between $L,R$, and $j-1$ old letters between $R,z$.
Identify $L=x$ if $i=1$ and $R=z$ if $j=1$.
Require every old predecessor of $y$ to precede $R$ and every old
successor to follow $L$. These words are precisely the projections
of the two classes, with the separators inserted in their unique
positions. Indeed, after erasing any newly inserted separators one can restore $y$
immediately before $v$ for $\Qa$ if $v\not<y$, and immediately after
$v$ for $\Pa$ if $v\not>y$. At least one choice works.

No unmarked letter is forced between two marks in this new order.
By \eqref{eq:reg} the only unmarked letters above a mark are old
successors of $y$, and those below a mark are old predecessors.
Thus Lemma~\ref{lem:exchange}(1) applies. When the letter in the
single position changes in a coupled step, the old letter now precedes
$L$ and the new letter previously followed $R$, by nesting at both
separators. Hence the old letter cannot be a successor of $y$, and
the new one cannot be a predecessor. If $M_a$ counts projected words
once each, $Q_a/M_a$ is therefore nondecreasing and $P_a/M_a$
nonincreasing on the support, which is an interval. This proves
\eqref{eq:anchor}, including zeros. Multiplying by $w(a)w(a')$ and
summing across any threshold shows that
\begin{equation}\label{eq:suffix}
 \Pa(b\ge h)\ge\Qa(b\ge h)\qquad(h\in\mathbb Z),\qquad b=|P|-i-j-2-a.
\end{equation}

\paragraph{Membership probabilities.}
Induct on $|C|$ for the restricted coupling at all admissible
weights. The empty case is immediate. First suppose $w$ is positive on the whole integer
line. Put $X_c=\ind_{\{c\in T\}}$ and
$\Delta_c=\Pa(X_c=1)-\Qa(X_c=1)$.
Conditioning on $X_d$ amounts to imposing $d<y$ or $y<d$.
This preserves \eqref{eq:reg} and both size conditions, since
$d$ was incomparable with both outer marks. It decreases $|C|$.
Any further memberships forced on a branch are fixed identically
in both laws. Consequently, for $c\ne d$, induction in each branch gives
\begin{equation}\label{eq:condition}
 \Delta_c\ge
 \big(\E_{\Qa}[X_c\mid X_d=1]-\E_{\Qa}[X_c\mid X_d=0]\big)\Delta_d .
\end{equation}
This follows by replacing the two conditional means under $\Pa$ by
their lower bounds under $\Qa$, keeping the $\Pa$ branch masses.

If $\Delta_c,\Delta_d<0$, applying \eqref{eq:condition} in both
directions gives $|\Delta_c|\le|\Delta_d|\le|\Delta_c|$ and
forces both conditional differences to equal one.
Then $X_c=X_d$ almost surely under $\Qa$, impossible since all
ideals have positive mass and some ideal separates the letters.
Thus if $\Delta_c<0$, every other $\Delta_d$ is strictly positive
and the conditional difference in \eqref{eq:condition} is negative.
Comparable letters have nested membership events, so $c$ must be
incomparable with every other letter of $C$.

\paragraph{Restoring the exceptional letter.}
Delete this $c$ and keep the same gaps and weights. The hypotheses
persist. Couple the resulting cuts $I,J$ for $\Qa,\Pa$, respectively,
by induction, so $I\subseteq J$ with at most one extra letter.
In this paragraph $H_K,D_K$ refer to the deletion. At gaps $(r,t)$
the prefix length there is $a_r(K)=|H_K|-r$. The ratios of the masses
with $c$ restored on the left or right to the mass at $K$ are
\begin{equation}\label{eq:restore}
 L_r(K)=\frac{u_r(H_K+c)}{u_r(H_K)}
              \frac{w(a_r(K)+1)}{w(a_r(K))},
 \qquad
 R_t(K)=\frac{u_t(D_K+c)}{u_t(D_K)} .
\end{equation}
Both placements are available since $c$ is isolated in $C$.
In either order $c$ is a maximal addition with predecessors independent
of $K$. Restoring it on the left raises the prefix length by one.

Now $H_J$ is $H_I$ with at most one maximal addition, incomparable
with $c$, and $D_I$ extends $D_J$ in the same way.
Also $a_{i+1}(J)-a_i(I)=|J\sm I|-1\le0$. Lemma~\ref{lem:one}
and the nonincreasing successive ratios of $w$ give
\begin{equation}\label{eq:compare}
                    L_{i+1}(J)\ge L_i(I),\qquad R_j(J)\le R_{j+1}(I).
\end{equation}
Under each original law the probability of $X_c=1$ is the mean
of the left ratio divided by the sum of the two means, taken under
the corresponding deletion law. Averaging \eqref{eq:compare}
contradicts $\Delta_c<0$.

Thus $\Delta_c\ge0$ for all $c$. This remains true for interval
support. On the finite range in use, extend the positive segment
geometrically on the left with a sufficiently large successive ratio
and on the right with a sufficiently small one, then let these ratios
tend to infinity and zero, respectively.

\paragraph{From single letters to a coupling.}
At this same $|C|$, put $N=|P|-i-j-2$ and induct on the length of
$\{0\le b\le N:w(N-b)>0\}$. For a family $\mathcal A$
of $\Pa$-cuts let $\mathcal N$ be all ideals obtained from members of
$\mathcal A$ by deleting at most one letter. By finite max-flow
min-cut, \eqref{eq:cover} is equivalent to
\begin{equation}\label{eq:hall}
                     \Pa(\mathcal A)\le\Qa(\mathcal N)
                          \quad\text{for every }\mathcal A.
\end{equation}
Indeed, connect a source to the $\Pa$-cuts and the $\Qa$-cuts to a
sink with capacities equal to their masses. Give the allowed edges
from $\Pa$ to $\Qa$ infinite capacity. The least cut capacity for
source-side family $\mathcal A$ on the left is
$1-\Pa(\mathcal A)+\Qa(\mathcal N)$.

Suppose \eqref{eq:hall} fails for $\mathcal A$. We use a conditioning argument in
the spirit of Feder and Mihail \cite[Lemma~3.2]{FM}.
For a binary statistic $X$ let $p,q$
be its probabilities of value one under $\Pa,\Qa$. Suppose $p\ge q$
and the desired couplings exist conditionally for each value occurring
under both laws. If $0<p<1$, put $A_s=\Pa(\mathcal A\mid X=s)$.
The conditional couplings send a cut in $\mathcal A$ into $\mathcal N$.
Hence $\Qa(\mathcal N)\ge q A_1+(1-q)A_0$, with a term of weight zero
omitted if that branch is absent under $\Qa$. Subtracting gives
\[
 0<\Pa(\mathcal A)-\Qa(\mathcal N)\le(p-q)(A_1-A_0).
\]
Since $p\ge q$, we must have $A_1>A_0$. Consequently
\[
 \cov_{\Pa}(\ind_{\mathcal A},X)=p(1-p)(A_1-A_0)>0.
\]
For constant $X$ under $\Pa$ the covariance is zero.

Apply this observation to each $X_c$, using the membership inequalities
just proved and the outer induction. Restoring fixed memberships
on a branch preserves the allowed edges. For the suffix length, write
$[l,u]$ for its allowed integer interval and $Y_h=\ind_{\{b\ge h\}}$.
For $l<h\le u$, \eqref{eq:suffix} gives the required order of the two
probabilities. Conditioning on $Y_h$ restricts $w$ to a shorter interval,
preserving log-concavity, so the inner induction supplies the conditional
couplings. When $l=u$ no thresholds are needed.

Now $b=l+\sum_{h=l+1}^{u}Y_h$, and counting positions on the two sides
of $y$ gives $|T|+b=|P|-|P_{<y}|-1-j$ under $\Pa$. Thus
\[
 \begin{aligned}
 0&=\cov_{\Pa}(\ind_{\mathcal A},|T|+b)\\
  &=\sum_{c\in C}\cov_{\Pa}(\ind_{\mathcal A},X_c)
    +\sum_{h=l+1}^{u}\cov_{\Pa}(\ind_{\mathcal A},Y_h).
 \end{aligned}
\]
All terms are nonnegative, and any varying membership would contribute
a strictly positive term. Thus the $\Pa$-cut must be deterministic,
say $J$.

In this last case the membership inequalities put every positive-mass
$\Qa$-cut $I$ inside $J$. Its suffix length is at most the deterministic
$\Pa$-length by \eqref{eq:suffix}, while the constant $|T|+b$ is one less
under $\Qa$. It follows that $|I|\ge |J|-1$. Pairing every such $I$
with $J$ gives \eqref{eq:cover} directly, contradicting failure of
\eqref{eq:hall}. This closes both inductions.
\end{proof}

\section{Inserting a letter in the first gap}\label{sec:limit}
\begin{proof}[Proof of Theorem~\ref{thm:main} under the extra hypotheses]
We prove \eqref{eq:first} even for the counts $\W$ weighted by $w(a)$
as above. For now retain the assumptions of Section~\ref{sec:move} and take $w$
strictly positive. Put $i=k+1$ and $j=\ell$.
Add a new letter $c$ with just the generating relations $x<c<y$.
This is a maximal addition on the left at every cut, incomparable
with $C$. Write $\W^+$ for the enlarged counts. For $r\ge2$,
\[
                    \W^+(r,t)=(r-1)\W(r-1,t),
\]
since deleting $c$ leaves precisely $r-1$ reinsertion positions
between $x,y$, all preserving the prefix at $x$.

Couple $I=T_{\Qa},J=T_{\Pa}$ in the original order by
the restricted case of Theorem~\ref{thm:coupling}. The left ratio in \eqref{eq:restore} now
counts all restorations. The same comparison as in \eqref{eq:compare}
gives
\[
 \frac{i\W(i,j)}{\W(i+1,j)}
  =\frac{\W^+(i+1,j)}{\W(i+1,j)}
  =\E L_{i+1}(J)\ \ge\ \E L_i(I)
  =\frac{\W^+(i,j+1)}{\W(i,j+1)}
  =\frac{(i-1)\W(i-1,j+1)}{\W(i,j+1)} .
\]
Here \eqref{eq:cut} ensures that no numerator cut is lost. Clearing
denominators gives \eqref{eq:first} with the claimed weight. The
geometric approximation used above permits interval support.
\end{proof}

\section{Removing the restrictions}\label{sec:remove}
All added letters are comparable with $y$, so every lift preserves the
cut $T$. We recover the weighted counts at each pair of gaps up to a
factor independent of $T$. This suffices for the coupling, since its
two laws are normalized separately. For \eqref{eq:first} the factors
must also cancel between the two products.

\subsection*{Making every cut available}
Retain \eqref{eq:reg}. Fix $m\ge\max(i,j)$ and add a chain of $m$
letters below $y$ and one of $m$ above $y$. Impose only the indicated
relations and their consequences. The lower chain is incomparable with
$x$, the upper with $z$. This supplies the two size conditions, but the
new letters can enter the old gaps.

To make such entries negligible, add two more chains of length $N$,
one below all \emph{old} letters and one above them. They have no
extra relations with the short chains. This preserves \eqref{eq:reg}.
Write $a'$ for the new prefix length at $x$ and use the shifted weight
$w(a'-N-m)$.

Write $A_N(h)=\binom{N+h}{h}$. Each old word has exactly $D_N=A_N(m)^2$
lifts in which both lower chains precede it and both upper chains
follow it, by independent shuffles at the two ends. They preserve both
gaps, and $a'=a+N+m$ recovers the old weight.

For any other lift, let $h$ lower short-chain letters precede the first
old letter and $h'$ upper short-chain letters follow the last.
The exterior shuffles give $A_N(h)A_N(h')$ possibilities.
At least one of $h,h'$ is less than $m$. Since
$A_N(s-1)/A_N(s)=s/(N+s)$ for $s\ge1$, we have
\[
                 \frac{A_N(h)A_N(h')}{D_N}\le\frac{m}{N+1}.
\]
The remaining letters have a bounded number of placements since $m$
and the old order are fixed. The shifted weight also has bounded
argument. Summing over $h,h'$ and the old words leaves an error
$O(N^{-1})$ in every normalized cell, even at a zero limiting count.

Since $D_N$ is common to all cells, we may divide \eqref{eq:first}
by $D_N^2$ and take limits. For \eqref{eq:hall}, normalize the counts
at each of the two gap pairs separately. Positive limiting totals
guarantee that the two laws exist for all sufficiently large $N$.
Every family inequality passes to the limit. This proves both results
under \eqref{eq:reg} alone.

\subsection*{Recovering exact gaps from larger gaps}
In any $n$-point order with $x<y<z$, consider two new marks $x',z'$
with just the generating relations
$x<x'<y<z'<z$. These satisfy \eqref{eq:reg} for $x',y,z'$.
Prescribing new gaps $r,t$ now allows \emph{all} old gaps $p\ge r,\ q\ge t$. Indeed, to place $x'$
one inserts it just after the letter $r$ places before $y$, and to
place $z'$ just before the letter $t$ places after $y$, counting in
the word before either insertion. These are the unique possible slots,
and the two inequalities say exactly that they lie between the old marks.

We separate the exact gaps from these larger pairs by weighting the
two exterior lengths through shuffles. Before inserting the new marks,
add chains of length $H$ below and above all old letters, respectively.
Add independent chains of length $H^2$ below $x$ and above $z$,
respectively. For a fixed old word with $a$ letters before $x$ and
$b$ after $z$, the lower short chain followed by the old prefix is
a fixed sequence of length $H+a$. The lower long chain shuffles freely
with it. The upper end is independent and gives the analogous count.
These additions preserve both old gaps and give exactly $B_H(a)B_H(b)$
lifts, where
\[
                    B_H(a)=\binom{H^2+H+a}{H^2}.
\]
Each additional exterior letter supplies asymptotically a factor $H$.
Indeed, for fixed $a$, including $a=0$,
\[
 \frac{B_H(a)}{B_H(0)}
 =\prod_{s=1}^{a}\frac{H^2+H+s}{H+s}
 =H^a\prod_{s=1}^{a}\frac{1+H^{-1}+sH^{-2}}{1+sH^{-1}}
 =H^a\big(1+O(H^{-1})\big).
\]

Now insert $x',z'$ as above. The new prefix length at $x'$ is
$a'=H+H^2+a+1+p-r$. Use the same shifted weight $w(a'-H-H^2-1)$
for every cell. Put
\[
                D_H(r,t)=B_H(0)^2 H^{n-1-r-t}.
\]
Since $a+b=n-1-p-q$, the contribution of this old word to cell $(r,t)$,
after division by $D_H(r,t)$, is zero if either slot is unavailable
and otherwise equals
\[
   w(a+p-r)\,H^{-(p-r)-(q-t)}\big(1+O(H^{-1})\big).
\]
Thus an excess of even one in either gap makes the contribution tend
to zero. When both gaps are exact the contribution tends to $w(a)$.
Summing over finitely many old words proves convergence at each fixed
cut and hence for the total counts.

As before, \eqref{eq:hall} passes to the limit whenever the two
limiting laws exist. Coupling the cuts and then sampling conditional
words proves Theorem~\ref{thm:coupling}. For the first bound,
\[
 D_H(k+2,\ell)D_H(k,\ell+1)=D_H(k+1,\ell)D_H(k+1,\ell+1),
\]
because the two sums of gap indices agree. Divide by this common
positive number before passing to the limit. No division by a word
count occurs, so zero limiting counts are allowed. Reversing the order
and the marks proves \eqref{eq:second} with the suffix weight after
$z$, completing Theorem~\ref{thm:main}.\hfill$\square$

\paragraph{Verification and disclosure.}
A separate Lean~4 companion verifies the five-word counterexample and
selected steps in the proofs, including the projected jump rates, the
conditional covariance argument and the shuffle estimates in both limits. Neither theorem is fully formalized. OpenAI Codex assisted with proofs,
literature search and checks, and generated most of the manuscript.


\begin{thebibliography}{9}
\small\raggedright\setlength{\itemsep}{3pt}
\bibitem{BFT}
G.~R. Brightwell, S.~Felsner and W.~T. Trotter,
\href{https://trotter.math.gatech.edu/papers/97.pdf}{Balancing pairs and the cross product conjecture},
\emph{Order} \textbf{12} (1995), 327--349.
\bibitem{Width}
S.~H. Chan, I.~Pak and G.~Panova,
\href{https://doi.org/10.1090/tran/8679}{The cross-product conjecture for width two posets},
\emph{Trans. Amer. Math. Soc.} \textbf{375} (2022), 5923--5961.
Numbering as in \href{https://arxiv.org/pdf/2104.09009v3}{arXiv:2104.09009v3}.
\bibitem{CPP}
S.~H. Chan, I.~Pak and G.~Panova,
\href{https://doi.org/10.4153/S0008414X24000087}{On the cross-product conjecture for the number of linear extensions},
\emph{Canad. J. Math.} \textbf{77} (2025), 535--562.
\bibitem{FM}
T.~Feder and M.~Mihail,
\href{https://www.math.cmu.edu/users/af1p/Teaching/MCC17/Papers/balmat.pdf}{Balanced matroids},
\emph{Proc. 24th Annual ACM Symposium on Theory of Computing}
(1992), 26--38.
\bibitem{FKG}
C.~M. Fortuin, P.~W. Kasteleyn and J.~Ginibre,
\href{https://doi.org/10.1007/BF01651330}{Correlation inequalities on some partially ordered sets},
\emph{Comm. Math. Phys.} \textbf{22} (1971), 89--103.
\bibitem{MaArrays}
N.~Ma, 2-simplex M-concave sum-convolution closure, universal
mixed-volume lifting, and asymptotically sharp cross-product inequalities
on unbounded-width posets, \href{https://zenodo.org/records/24726353}{Zenodo, 1 December 2026},
\href{https://doi.org/10.5281/zenodo.24726353}{doi:10.5281/zenodo.24726353}.
\bibitem{MaRanks}
N.~Ma, Shifted-clock and 3-swap Markov couplings on finite posets,
\href{https://zenodo.org/records/24813001}{Zenodo, 4 December 2026},
\href{https://doi.org/10.5281/zenodo.24813001}{doi:10.5281/zenodo.24813001}. Short title. Numbering follows the deposited PDF.
\bibitem{V}
J.~T. Virtanen, An inclusion coupling of prefix laws and the Chan--Pak
rank inequality for all finite posets,
\href{https://arxiv.org/abs/2610.25227}{arXiv:2610.25227}.
\end{thebibliography}
\end{document}